\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[margin=1.05in]{geometry}
\usepackage[hidelinks,pdfauthor={Zhonghan Wang},pdftitle={Recovering a Jacobi ordering from one coefficient of a critical energy}]{hyperref}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Disc}{Disc}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\wt}{wt}
\DeclareMathOperator{\Cat}{Cat}
\newcommand{\Q}{\mathbb Q}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\mathrm d}
\title{Recovering a Jacobi ordering from one coefficient\\of a critical energy}
\author{Zhonghan Wang}
\date{\small\href{https://orcid.org/0009-0005-0318-3804}{ORCID 0009-0005-0318-3804}}
\begin{document}
\maketitle
\begin{abstract}
Consider a Jacobi matrix approaching a diagonal matrix as two eigenvalues
coalesce at opposite ends of the path. We single out the nearby saddle
of the sum of squared off-diagonal entries, counted once per edge. Given
the unordered set of $m$ remaining eigenvalues, what can a single
coefficient of the critical value tell us about their order? In a
normalized collision parameter, the coefficient of degree $d+1$ generically
determines exactly the two strings of length $\min(d,\lfloor m/2\rfloor)$
read inwards from the ends, up to exchanging the strings. In particular,
each sufficiently high coefficient separately determines the order up
to reversal. We prove this by sending selected eigenvalues to infinity
and computing a pole whose leading coefficient contains a Catalan number.
The resulting orders of contact give an exact discriminant valuation for
a local factor and a finite test for the global implicit equation.
For four vertices we reconstruct this equation and certify its
weight $54$ and degree $24$ in the energy.
\end{abstract}

\section{The inverse problem}
On a path with a prescribed simple spectrum, every permutation of the
eigenvalues gives a diagonal matrix. The geometry of this isospectral
manifold was studied by Tomei \cite{Tomei}. Leite, Saldanha and Tomei
construct a chart around each such matrix
\cite[Theorem~3.5, arXiv version]{LSTatlas} and use bidiagonal
coordinates to reconstruct a tridiagonal matrix from spectral data
\cite{LSTrec}. Here the unknown is discrete. Two eigenvalues approach
one another, and we know that in the limit they occupy opposite ends.
We seek the order of the remaining eigenvalues. Our datum is one
Taylor coefficient of a scalar critical value.

A related depth principle holds in local inverse spectral theory.
Under the hypotheses of \cite[Theorem~4.4]{GKM}, agreement of
left Weyl matrices up to $O(|z|^{-N})$ along a nonreal ray
determines a segment of Jacobi coefficients. Here the supplied
unordered spectrum plays an essential role. We can discard all
lower coefficients of the critical energy and still recover the
positions detected at the specified order.

Fix $n\ge4$, $m=n-2$, $k=m+1$, and $q=\lfloor m/2\rfloor$.
Our symmetric tridiagonal matrix $J$ has diagonal entries $x_0,\ldots,x_k$ and entries
$u_i$ at $(i-1,i)$ and $(i,i-1)$, $1\le i\le k$. Set
$b_i=u_i^2$ and $E=\sum_i b_i$. We use $b_i$ as algebraic coordinates
and take $u_i>0$ on the real branch. The prescribed characteristic
polynomial is
\begin{equation}\label{target}
 P_*(w)=\prod_{i=1}^m(w-\mu_i),\quad A=P_*(0),\quad
 s=T^k/A^2,\qquad \chi_*(w)=(w^2-s)P_*(w).
\end{equation}
The $\mu_i$ are independent indeterminates, or distinct nonzero
real numbers in local analytic statements. Translating a matrix by
a scalar leaves $E$ unchanged. We put the midpoint of the colliding
roots at zero. In the isospectral set we consider the critical point of $E$ specified locally by
\[
 x(0)=(0,\mu_1,\ldots,\mu_m,0),\qquad b_i=T+O(T^2).
\]
Its existence and local uniqueness are proved in Section~\ref{loc}.
For its critical value and our two fields write
\[
 e(T)=\sum_{j\ge1}e_jT^j,\qquad
 K=\Q(\mu_1,\ldots,\mu_m),\quad K_0=K^{S_m},
 \qquad \iota(i)=m+1-i.
\]
The unordered roots, including their scale relative to the
collision center, are known. The normalization in \eqref{target} matters. For a positive
eigenvalue gap $g$ it gives $T=(A^2g^2/4)^{1/k}$ on the real branch.
Thus $T$ is known without the order. We call the ordered list of the
$\mu_i$ a word. Its two inward strings of length $h$ are
$(\mu_1,\ldots,\mu_h)$ and $(\mu_m,\ldots,\mu_{m-h+1})$.

\begin{theorem}[One coefficient]\label{main}
For each integer $d\ge1$ put $h=\min(d,q)$. Two orderings give
the same $e_{d+1}$ in $K$ exactly when their two inward strings
of length $h$ agree, allowing the exchange of the ends. In particular
\[
 [K_0(e_{d+1}):K_0]=\frac{m!}{2(m-2h)!},\qquad
 K_0(e_{d+1})=K^{\langle\iota\rangle}\quad(d\ge q).
\]
When $m\ge3$, the first index for full recovery is $q+1$, even
if all earlier coefficients are used together. For $m=2$ there
is only one orbit to recover.
\end{theorem}

\paragraph{Quantifiers and sharpness.}
With six interior roots the coefficients $e_2,e_3,e_4$
separately distinguish $15,180,360$ classes. Every fixed coefficient
from $e_4$ onward distinguishes all $360$. For any fixed finite set
of indices the assertions hold off a proper algebraic exceptional
set of spectra. Indeed, clear the finitely many denominators and
exclude the zeros of nonzero pairwise differences. Taking the countable
union of these exceptional sets proves simultaneous recovery at all
eligible indices for almost every real spectrum, and in particular
for algebraically independent roots. This argument supplies no single
nonempty Zariski open set for all indices. Even the first nontrivial
coefficient can lose information on a special spectrum. For the three
interior roots $1,-1,2$, the end pairs $\{1,2\}$ and $\{-1,2\}$
both give $e_2=-5/4$, whereas $\{1,-1\}$ gives $-2$.
Indeed $e_2=-\mu_1^{-2}-\mu_m^{-2}$ by the first correction to
the energy. Thus even when each slot is visible, numerical equality
can identify two different reversal classes.

\paragraph{Proof strategy.}
At depth $d$ the expansion of $e/T$ sees at most $d$ steps from each end. This explains why permutations in the middle are invisible.
The converse requires a signal from every visible vertex at the
\emph{same} prescribed order, however high. We first move unneeded
roots to infinity. A joint implicit function argument preserves all
coefficients and cuts the two end strings apart. Within a surviving
string we then let its last two roots coalesce. The singular two-site
problem supplies a square root, while the propagation to the end sums
over all shortest contributions. The resulting pole detects whether
a given new letter adjoins the known string.

\paragraph{From the germ to a polynomial.}
Let $\Pi(c,Y)$ be the primitive equation of this energy over the
centered characteristic coefficients $c_2,\ldots,c_n$.
Section~\ref{discs} exhibits a factor of degree $(n-1)!/2$ over a
series ring at the spectral discriminant and computes the valuation
of its energy discriminant. A contact test in Section~\ref{cert}
certifies a multiple of $\Pi$ by substituting just one symbolic
branch. If $\Pi$ and the proposed polynomial have weights bounded by
$W,V$ respectively, the test needs orders only through
$\lfloor WV/n!\rfloor$. We give an explicit $W$ in
Section~\ref{weight}. For $n=4$ a modular rank computation proves
that the resulting bound $54$ is attained. We recover the integer
equation itself. Its degree in energy is $24$. Two additional
double roots explain why the local discriminant exponent $2$
increases to $4$ for the full equation.

\section{A regular local stationary problem}\label{loc}
Let $b_i=Tz_i$ and $Z=\prod_i z_i$. For the interior Jacobi block
$J_I$ on $1,\ldots,m$ write $P(w)=\det(wI-J_I)$, $p=P/A$,
$p_*=P_*/A$. Denote the two extreme diagonal entries of
$(wI-J_I)^{-1}$ by $R_L,R_R$. Put
\[
 f_L=w-x_0-Tz_1R_L,\qquad f_R=w-x_k-Tz_kR_R.
\]
Schur complementation at the two endpoints gives the following
identity near $w=0$ for the full characteristic polynomial $\chi$,
\begin{equation}\label{schur}
 \chi/A=p f_L f_R-sZ/p .
\end{equation}
Indeed the off-diagonal entry of the inverse interior block between
its two ends is the product of its off-diagonal entries divided by
$P$. All determinant identities use only the squared edges.

\begin{proposition}\label{saddle}
The branch specified in Section~1 exists uniquely as a germ and
$e_j\in K$, with $e_1=k$. For real distinct nonzero $\mu_i$ and
small $T>0$, it is a nondegenerate critical point of Morse index one
on the isospectral manifold. Reversal preserves its energy.
\end{proposition}
\begin{proof}
Replace the two endpoint diagonals by $\eta=f_L(0)$ and
$\theta=f_R(0)$. First solve $\chi(\mu_i)=0$ for the interior
diagonals, keeping both endpoint coordinates free. An equivalent
system is
\begin{equation}\label{root}
 x_i-\mu_i=-T\bigl(z_i R_-^{(i)}(\mu_i)+
                    z_{i+1} R_+^{(i)}(\mu_i)\bigr).
\end{equation}
Here the resolvents belong to the two chains after deleting vertex
$i$ and are evaluated at the vertices adjacent to $i$. Denominators
are units at the base point and the Jacobian in $x_1,\ldots,x_m$
at $T=0$ is the identity. Now solve $\chi'(0)=\chi_*'(0)$, where
a prime denotes a derivative in $w$. With unmarked evaluations at zero
this equation reads
\begin{equation}\label{derivative}
 p'\eta\theta+p(f'_L\theta+f'_R\eta)+sZp'/p^2=-s p_*'.
\end{equation}
Its $\theta$ derivative at $T=\eta=\theta=0$ is $1$. In particular
$\theta(T,z,0)$ is divisible by $s$. The one remaining equation is
\[
 C=s(Z-p(0))-p(0)^2\eta\theta=0 .
\]
Indeed $\chi-\chi_*$ has degree at most $m+1$ and we have imposed
$m$ distinct evaluations and the value and derivative at zero.

At fixed $T\ne0$, stationarity of $E/T=\sum z_i$ requires
$C_\eta=0$, since otherwise $z$ varies freely. At $T=\eta=0$,
$\theta_\eta=-1$, hence $C_{\eta\eta}=2$. Furthermore
$C_\eta(T,z,0)\in(s)$. The unique solution $\eta=H(T,z)$
of $C_\eta=0$ therefore lies in $(s)$, by factoring
$C_\eta(T,z,H)-C_\eta(T,z,0)$ as $H$ times a unit.
So does $\theta(T,z,H)$. With $\xi=\eta-H$ we have
\[
 C=sD(T,z)+\xi^2 U(T,z,\xi),\qquad
 D=C(T,z,H)/s,\quad D(0,z)=Z-1,\quad U(0,z,0)=1 .
\]
Thus the analytic system to solve at $\xi=0$ is
\begin{equation}\label{lag}
 D=0,\qquad \one=\lambda D_z,\qquad z(0)=\one,\quad\lambda(0)=1.
\end{equation}
The homogeneous linearization says
$\sum \dd z_i=0$ and
$\one\,\dd\lambda+(\one\one^t-I)\dd z=0$. It has zero kernel.
These successive implicit function arguments give both analytic
existence and a recursive solution over $K$. For $T\ne0$ the original
constraints are regular since $D_z$ is nonzero. On the tangent space
$D_z^t\dd z=0$ the constrained second variation of $E/T$ is
\[
 -\lambda\left(\dd z^tD_{zz}\dd z+2s^{-1}U(T,z,0)(\dd\xi)^2\right).
\]
Indeed $D_{zz}$ limits to $\one\one^t-I$ on the initial tangent
hyperplane $\sum\dd z_i=0$. The first summand after multiplication
by $-\lambda$ is thus positive definite on a $(k-1)$-dimensional
space, and the second is negative for $T>0$ small.
The squared edges are positive there. Reversal takes the specified
branch to the unique one for the reversed word.
\end{proof}

\subsection{Comparing critical values at a fixed order}
We record a useful variation rule. Suppose two constraints
$\Phi(\rho,z)$ and $\widetilde\Phi(\rho,z)$ start at
$\sum_i\log z_i$ for $\rho=0$. Write $F,\widetilde F$ for the
corresponding critical values of $\sum z_i$ with $z(0)=\one$. If
$\widetilde\Phi-\Phi=\rho^a L(z)+O(\rho^{a+1})$ with $a\ge1$, then
\begin{equation}\label{envelope}
 \widetilde F-F=-\rho^a L(\one)+O(\rho^{a+1}).
\end{equation}
Indeed the Lagrange systems have invertible linearization
$\sum_i\dd z_i=0$, $\dd\lambda-\dd z_i=0$. Their solutions
therefore agree below order $a$. Subtracting the constraints at
order $a$ leaves the sum of the new $z$-increments plus $L(\one)$.
The hypothesis must hold for free $z$ so that it also controls
the gradient equations.

\subsection{Locality before the two ends meet}
Put $\Psi=\log Z-\log(Z-D)$ near the initial point. It defines
the same constraint. The following identity holds after the interior
and derivative equations have been imposed, including off the surface
$C=0$,
\begin{equation}\label{identity}
 p f_L f_R-sZ/p=(w^2-s)p_*(w)
 -\frac{C}{p(0)}(1-p_*'(0)w)p_*(w).
\end{equation}
Indeed the difference from the target is divisible by $p_*$ with
linear quotient, and its constant and linear coefficients are
$-C/p(0)$ and zero. At $\eta=H$, comparison of the $w^2$ coefficients
gives $p(0)f'_L(0)f'_R(0)=1+O(s)$. Consequently
\begin{equation}\label{local}
 \Psi=\sum_i\log z_i+\log f'_L(0)+\log f'_R(0)+O(T^k).
\end{equation}
All expansions here hold with $z$ free near $\one$.

\begin{lemma}\label{locality}
For $1\le d<k$, the coefficient $e_{d+1}$ depends only on the
first $d$ interior vertices from either end. In particular
$e_2=-\mu_1^{-2}-\mu_m^{-2}$.
\end{lemma}
\begin{proof}
For $a<k$, the coefficient $[T^a]x_i$ uses only initial diagonals
at distance at most $a$ from $i$. The assertion starts with $a=0$.
In the recursion $R=(w-x-TzR_{\rm next})^{-1}$, reaching a site
$j$ from $i$ in \eqref{root} costs $|j-i|$ powers of $T$,
including the initial $T$. Any correction to $x_j$ used at this
order therefore has index at most $a-|j-i|$, and induction gives
the claim. The endpoint formulas obey the same recursion modulo
$T^k$ since $H,\theta$ vanish to that order. This proof also
applies to $f'_L,f'_R$, since differentiation in $w$ costs no
powers of $T$. By \eqref{local} the same bound holds for the
constraint through order $d$, hence for its critical value by
\eqref{envelope}. The order-one perturbation of $\sum\log z_i$
is $z_1/\mu_1^2+z_k/\mu_m^2$, which gives the formula for $e_2$.
\end{proof}

\section{A specialization valid at every order}\label{special}
The obstacle to using \eqref{local} at high orders is the remainder.
We eliminate it by a specialization made before extracting coefficients.

\begin{lemma}[Keeping a subset of the roots]\label{infty}
Retain any proper subset of the interior roots and replace the rest by
$\nu_j/\varepsilon$, with distinct nonzero $\nu_j$. Every coefficient
of $e(T)$ has a finite limit at $\varepsilon=0$. In this limit the
stationary problem for $e/T$ is to make $\sum_{i=1}^k z_i$ stationary
under the single constraint
\begin{equation}\label{inf}
 \Psi_\infty=\sum_{i=1}^k\log z_i+
        \log f'_L(0)+\log f'_R(0)=0 .
\end{equation}
Each end uses only the uninterrupted string of retained roots next
to that end. For an empty string the corresponding derivative is $1$.
All $k$ edge variables remain in the sum and product.
\end{lemma}
\begin{proof}
Use $y_i=x_i-\mu_i$ as unknowns in \eqref{root}. At a retained
evaluation point the reciprocal denominator at a distant vertex
is $\varepsilon$ times a unit. When evaluating at a distant root
all other diagonal differences have this same reciprocal behavior.
This follows recursively from the end of each continued fraction,
using distinct $\nu_j$. The endpoint formulas for $x_0,x_k$ involve
only resolvents at zero, which are regular as well. The system in
$y$ thus has coefficients regular jointly in $T,\varepsilon$ with
identity Jacobian at $T=0$. Dividing each row of the interior
determinant by $-\mu_i$ shows that $p,p'$ are regular near $w=0$.
Equivalently one may use the continuant with off-diagonal entries
$1$ and $b_i$ to avoid taking square roots. The constant $p(0)$
is a unit, and $s=T^k/A^2$ vanishes at $\varepsilon=0$.

More explicitly, if $b$ roots are sent away, then
$s=T^k\varepsilon^{2b}$ times a unit. We work in the power series
ring in $T,\varepsilon,z-\one$ over the field of the finite roots
and the $\nu_j$, adjoining the endpoint variables while they are
free. In this ring divisibility by $T^k$ alone would be insufficient.
The unit derivatives in \eqref{derivative} and in the equation
$C_\eta=0$ remain units in this joint local ring. The arguments
$H,\theta(T,z,H)\in(s)$ still apply, so $D$ is regular even at
$\varepsilon=0$. In fact, writing $H=sH_1$ and
$\theta(T,z,H)=sH_2$ gives $D=Z-p(0)-s p(0)^2H_1H_2$.
Regularity also holds for the solution of \eqref{lag}.
This justifies commuting specialization with each coefficient
extraction. At $\varepsilon=0$ the identity \eqref{identity} reduces
to $p f_L f_R=w^2p_*$, since $C=sD$. Both endpoint values are zero.
Hence $p(0)f'_L(0)f'_R(0)=1$ exactly and $D=Z-p(0)$.
The first distant vertex stops each continued fraction. In the
equations for a retained component, every term reaching a removed
vertex therefore drops out. The implicit solution on that component
is unique, so its diagonals also no longer depend on the other
components. This proves \eqref{inf}. In particular, a string attached to the left endpoint
has the retained roots on that string and the eigenvalue zero. The interior equations enforce those roots, and $f_L(0)=0$
enforces the last one. The right endpoint works the same way.
\end{proof}

Write $e^{[r]}$ for the limiting energy when just the first $r$
interior roots are kept. We only need $r\le q$. No modification of the measured data
is needed. The specialization will be applied to a hypothetical
identity of rational functions.

\begin{lemma}[Endpoints]\label{ends}
Keeping one non-end root gives $e=kT$. Keeping a single end root
$a$ gives, for every $d\ge1$,
\begin{equation}\label{single}
 e^{[1]}_{d+1}=-\frac{2a^{-2d}}{d(d+1)}
 [v^{d-1}](1-2v)^{-(k-1)(d+1)/k}\ne0 .
\end{equation}
\end{lemma}
\begin{proof}
The empty-end case follows from $Z=1$. For a left end set $x=x_0/a$
and $t=T/a^2$. The two by two block has eigenvalues $0,a$,
so $tz_1=x(1-x)$ and $Z=1-x$. The other $k-1$ edge variables
are equal by stationarity at fixed $x$. Consequently
\[
 e/a^2=x(1-x)+(k-1)(t^k/x)^{1/(k-1)} .
\]
Stationarity in $x$ gives
\[
 t=x(1-2x)^{(k-1)/k},\qquad e/a^2=kx-(2k-1)x^2.
\]
Differentiate along the stationary solution to obtain
$\dd(e/a^2)/\dd t=k(1-2x)^{1/k}$. Lagrange inversion for this
last expression gives \eqref{single}. Its displayed coefficient
is positive before multiplication by the negative prefactor.
\end{proof}

\section{The pole that detects the next neighbor}
A new root retained behind a deleted vertex has no effect on the
constraint. To detect adjacency we show that a root retained just
next to the string has an effect at \emph{every} order from its
first appearance onwards.
Let $2\le r\le q$, $l=r-1$, $a=\mu_l$, $\mu_r=a-\delta$.
Define, in descending order,
\begin{equation}\label{transfer}
 A_l=1,\quad
 A_i=-\sum_{j=i+1}^l
 \frac{A_j}{\prod_{v=i+1}^j(\mu_i-\mu_v)^2},
 \qquad
 B(w)=\sum_{j=1}^l\frac{A_j}{\prod_{v=1}^j(w-\mu_v)^2}.
\end{equation}
Here $A_i$ denotes a transfer coefficient, distinct from the constant
$A$ of \eqref{target}. Set $\Cat_j=\binom{2j}{j}/(j+1)$.

\begin{proposition}[Leading pole]\label{pole}
For every $d\ge r$,
\begin{equation}\label{poleformula}
 e^{[r]}_{d+1}
 =-\Cat_{d-r}B'(0)\,\delta^{-2(d-r)-1}
     +O(\delta^{-2(d-r)}),\qquad B'(0)\ne0\ \mathrm{in}\ \Q(\mu_1,\ldots,\mu_l).
\end{equation}
\end{proposition}
\begin{proof}
In the specialized problem put $T=\delta^2\tau$. Compare the strings
of lengths $r$ and $l$, in this order, using $\nabla$ to denote their
difference. First keep the same free $z$ for both. Estimates in
$\delta$ are in the formal ring with parameters $\tau$ and $z-\one$.

\emph{The last two vertices.}
Put $x_l=a+\delta u$, $x_r=a-\delta+\delta v$. Eliminate the
vertices preceding them in the determinant at $a$ and $a-\delta$.
Their diagonal correction to the first of these two vertices is
$O(T)$, since the preceding resolvent has a unit denominator there.
After division by $\delta^2$ the two equations modulo $\delta$ are
\[
 -u(1-v)-\tau z_r=0,\qquad (1+u)v-\tau z_r=0 .
\]
Their Jacobian at $u=v=\tau=0$ is invertible. For the earlier vertices use their Schur equations at
$0,\mu_1,\ldots,\mu_{l-1}$. They are regular with identity
linearization in the earlier diagonals and zero derivatives in
$u,v$ at the origin. Thus the joint system is regular, including
when $l=1$. After inverting $\delta$, uniqueness in the parameter
$\tau$ identifies its solution with the substituted original germ.
The shorter string has $x_l=a+O(\delta^2)$. We obtain
\[
 \nabla x_l=\delta U_0+O(\delta^2),\qquad
 U_0=\frac{\sqrt{1-4\tau z_r}-1}{2}.
\]

\emph{Propagation to the left.}
For $1\le i\le l$ we claim that
\begin{equation}\label{diff}
 \nabla x_i=\delta T^{l-i}
       \left(\prod_{v=i+1}^l z_v\right) A_i U_0
         +O(\delta^{2(l-i)+2}).
\end{equation}
For clarity, the fraction $R=(w-x-TzR_{\rm next})^{-1}$ obeys
the exact difference identity
$\nabla R=R_{\rm long}R_{\rm short}
  (\nabla x+Tz\nabla R_{\rm next})$ on a common vertex.
The missing tail in the short chain is assigned zero resolvent.
For $i<l$, applying this identity to \eqref{root} at $\mu_i$
gives the coefficient of $\nabla x_j$, $i<j\le l$, as
\[
 -T^{j-i}\frac{\prod_{v=i+1}^j z_v}
                {\prod_{v=i+1}^j(\mu_i-\mu_v)^2}
       +O(\delta^{2(j-i)+1}).
\]
The added tail itself contributes $O(T^{r-i})$ since $\mu_i\ne a$.
The coefficients from $j<i$ are $O(T^{i-j})$, including the
endpoint $j=0$, whose equation is $x_0=-Tz_1R_L(0)$.
To justify the orders simultaneously, move the unknown differences
at $0,\ldots,l-1$ to the left. Their matrix is $I$ plus off-diagonal
entries $O(T^{|i-j|})$. In its geometric-series inverse any path from
$l$ to $i$ costs at least $T^{l-i}$, and equality requires strictly
decreasing indices. Terms starting at the added tail cost at least
$T^{r-i}$. Summing the shortest contributions gives exactly the
recursion \eqref{transfer}, proving \eqref{diff}.

\emph{Change in the critical value.}
Applying the difference identity once more, now to $R_L(w)$ near
zero, the first contribution from vertex $j$ contains
$T^{j-1}z_2\cdots z_j/\prod_{v=1}^j(w-\mu_v)^2$ multiplying
$\nabla x_j$. The direct tail costs $T^l$. Differentiating in $w$
and using $f'_L=1-Tz_1R'_L$ yields
\begin{equation}\label{variation}
 \nabla\Psi_\infty
  =-\delta^{2l+1}\tau^l(z_1\cdots z_l)B'(0)U_0
    +O(\delta^{2l+2}).
\end{equation}
As $a$ tends to zero with the earlier roots fixed and generic,
all $A_i$ stay bounded. Only the last term in $B'(0)$ has a cubic
pole, with coefficient $2\prod_{v<l}\mu_v^{-2}$. This proves
nonvanishing.

Apply \eqref{envelope} with $\rho=\delta$ over the coefficient
ring of series in $\tau$. Both constraints reduce to $\sum\log z_i$
at $\delta=0$ and \eqref{variation} holds with $z$ free. Consequently
\[
 \nabla(e/T)=\delta^{2l+1}\tau^l B'(0) U_0|_{z=\one}
              +O(\delta^{2l+2}).
\]
Here
$U_0|_{z=\one}=-\sum_{j\ge1}\Cat_{j-1}\tau^j$.
The coefficient of $\tau^d$ on the energy side is
$\delta^{2d}(e^{[r]}_{d+1}-e^{[l]}_{d+1})$. The shorter coefficient
does not involve $\delta$. This proves \eqref{poleformula}.
\end{proof}

\noindent
For instance, when $r=2$ the transfer function is simply
$(w-a)^{-2}$. The leading term in \eqref{poleformula} is then
$-2\Cat_{d-2}/(a^3\delta^{2d-3})$. In particular the pole is
simple at $d=2$ and grows by two orders at each subsequent step.

\begin{proof}[Proof of Theorem~\ref{main}]
Suppose two words give identical rational functions $e_{d+1}$.
Retain one root at a time as in Lemma~\ref{infty}.
Lemma~\ref{ends} detects the pair of ends from $e_{d+1}$ alone.
Reverse one of the two words if necessary so that both ends match.

Suppose both strings of length
$r-1$ are fixed pointwise, $2\le r\le h$. Retain the first $r-1$
roots on the left and the next left root in the first ordering.
If this last root is elsewhere in the other ordering, a distant
vertex separates it from the left string and the rightmost interior
root is distant. The second limiting coefficient is independent of
the extra root. The first has a true pole by Proposition~\ref{pole}.
This contradiction fixes the next left root, and the same argument
fixes the next right root.

Conversely, when $d<q$, Lemma~\ref{locality} allows any
permutation of the remaining middle. For $d\ge q$ at most one
root remains. Reversal always preserves the coefficient. Thus
the stabilizer has order $2(m-2h)!$. Orbit--stabilizer and the
Galois correspondence for $K/K_0$ prove the field statements.
For $q>1$ the preceding coefficients leave at least two middle
roots interchangeable, while for $q=1$ the only earlier coefficient
is the constant $k$. This proves the minimality assertion.
\end{proof}

\begin{corollary}[A rational decoding formula]\label{decode}
For $d\ge q$, let $a_\alpha$ be the values of $e_{d+1}$ on the
$M=m!/2$ words modulo reversal. Form the reversal-invariant
adjacency polynomial of a word $\alpha$ with entries $v_i$,
\[
 G_\alpha(X,W)=\sum_{i=1}^{m-1}
 \bigl(L_{v_i}(X)L_{v_{i+1}}(W)+L_{v_{i+1}}(X)L_{v_i}(W)\bigr),
 \qquad L_v(X)=\frac{P_*(X)}{(X-v)P_*'(v)} .
\]
Then
\[
 G(X,W,Y)=\sum_\alpha G_\alpha(X,W)
       \prod_{\beta\ne\alpha}\frac{Y-a_\beta}{a_\alpha-a_\beta}
       \in K_0[X,W,Y].
\]
Evaluating at the observed coefficient and two given roots tests
whether they are neighbors. Traversing the resulting path recovers
the word up to reversal.

\end{corollary}
\begin{proof}
The denominators are nonzero by Theorem~\ref{main}. Relabeling
the roots permutes the summands. The two assertions now follow
from Lagrange interpolation and $L_v(w)=\mathbf 1_{v=w}$ for roots
$w$ of $P_*$. This construction uses all $M$ words.
\end{proof}

\section{The implicit equation at the spectral discriminant}\label{discs}
Center the spectrum by subtracting its mean. Let $c_j$ be the
coefficient of $w^{n-j}$ in its monic characteristic polynomial,
so $c_1=0$. Under \eqref{target} these coefficients are denoted
$c_j(s)$. Put $\mathcal A=\Q[c_2,\ldots,c_n]$ and
$\Delta=\prod_{i<j}(\lambda_i-\lambda_j)^2$, where the $\lambda_i$
range over all $n$ roots. The substitution into $K[s]$ is injective
on $\mathcal A$ since choosing any pair in a general centered spectrum
and subtracting its midpoint realizes that spectrum after recentering.
This choice and the ordering of the remaining roots have only finitely
many possibilities.

The branch is algebraic. All the implicit equations through
\eqref{lag} use rational operations and implicit differentiation.
At a generic nonzero $T$ one may clear denominators and adjoin the
derivative variables via linear systems with invertible matrices.
The nonsingular Jacobians in Section~\ref{loc} then give an isolated
point of a polynomial system over $K(T)$, so its coordinates are
algebraic over that field. Thus $e$ is algebraic over $K(T)$, a finite
extension of $\operatorname{Frac}(\mathcal A)$ under this substitution.
Let $\Pi(c,Y)=\sum_j P_j(c)Y^j$ be its primitive irreducible
equation over $\mathcal A$, unique up to a rational scalar.
It is weighted homogeneous for $\wt(c_j)=j$, $\wt(Y)=2$ since scaling $\mu$ by $t$ and $T$ by $t^2$ scales the energy by $t^2$,
so the kernel ideal is graded and principal.

\begin{lemma}\label{val}
For every nonzero $g\in\mathcal A$,
$\ord_s g(c(s))=v_\Delta(g)$.
\end{lemma}
\begin{proof}
One has
\[
 \Delta(c(s))=sD_0(s),\qquad
 D_0(s)=4\prod_i(\mu_i^2-s)^2\prod_{i<j}(\mu_i-\mu_j)^2 .
\]
Over an algebraic closure every repeated-root polynomial with
trace zero is obtained by moving a repeated root to zero, listing the
others with multiplicity and recentering. Thus the hypersurface is
the image of an irreducible parameter space. The locus with exactly
one double root and all other roots distinct is dense,
and the displayed simple zero shows that the discriminant is reduced.
Therefore the kernel at $s=0$ is precisely $(\Delta)$. Removing
the highest power of $\Delta$ in $g$ proves the assertion.
\end{proof}

Write $e_\alpha$ for the series on a word modulo reversal and set
$M=m!/2$, $N=kM$. Over an extension containing the $k$th roots of unity, put
\begin{equation}\label{localfactor}
 \mathcal B(s,Y)=
 \prod_{\alpha}\prod_{\zeta^k=1}(Y-e_\alpha(\zeta T)),\qquad
 T^k=A^2s.
\end{equation}
The linear term distinguishes phases and Theorem~\ref{main}
distinguishes words at fixed phase. The product is invariant under
phase rotations, conjugation of roots of unity and relabeling, hence
belongs to $K_0[[s]][Y]$. Each factor is a root factor of
$\Pi(c(s),Y)$. Monic division by $\mathcal B$ gives
\begin{equation}\label{factor}
 \Pi(c(s),Y)=\mathcal B(s,Y)\,\mathcal H(s,Y),
 \quad\mathcal H\in K_0[[s]][Y].
\end{equation}
In particular $\deg_Y\Pi\ge N$. This does not require a unit
leading coefficient for $\Pi$.

\begin{theorem}[Two discriminant bounds]\label{bounds}
With $M=m!/2$ and $q=\lfloor m/2\rfloor$,
\begin{align}
 \Delta^{\max(0,M-\lfloor j/k\rfloor)}&\mid P_j, \label{coeffdiv}\\
 \Delta^{E_n}&\mid\Disc_Y\Pi,\qquad
 E_n=M\left((k+1)M-2+
    \sum_{i=1}^{q-1}\big((m-2i)!-1\big)\right). \label{discdiv}
\end{align}
The latter exponent is exact for $\ord_s\Disc_Y\mathcal B$.
It can be strictly smaller than the global order (Corollary~\ref{exact}).
\end{theorem}
\begin{proof}
With local weights $\wt(s)=k$ and $\wt(Y)=1$, the lowest part of
$\mathcal B$ is $(Y^k-k^k A^2 s)^M$. Thus \eqref{factor} has no
monomial of local weight below $N$, proving \eqref{coeffdiv}
by Lemma~\ref{val}.

Let $j(\alpha,\beta)$ be the first depth at which distinct words
separate, so their energy difference starts in degree $1+j(\alpha,\beta)$.
The $s$-order of a root difference for distinct phases is $1/k$.
With the same phase it is $(1+j(\alpha,\beta))/k$. Counting ordered
pairs of different roots gives
\[
 \ord_s\Disc_Y\mathcal B
   =M(kM-1)+\sum_{\alpha\ne\beta}j(\alpha,\beta).
\]
For a fixed $\alpha$ there are $M-1$ other words initially and
$(m-2i)!-1$ others still agreeing after depth $i$, for $1\le i<q$.
Summing these counts proves the formula for $E_n$. For a
positive-degree cofactor in \eqref{factor} use
$\Disc(\mathcal B\mathcal H)=
\Disc(\mathcal B)\Disc(\mathcal H)\Res(\mathcal B,\mathcal H)^2$.
The additional factors belong to the series ring. A scalar cofactor contributes
$\mathcal H^{2N-2}$. Lemma~\ref{val} now proves \eqref{discdiv}.
\end{proof}

\begin{corollary}[Leading blocks]\label{block}
Write $h_\alpha$ for the compositional inverse of $e_\alpha$,
$p_\alpha(Y)=(Y/h_\alpha(Y))^k$, and $H_0(Y)=\Pi(c(0),Y)/Y^N$.
For $0\le l\le M$ let $\sigma_{M-l}$ denote the elementary
symmetric polynomial of degree $M-l$ in the $M$ series $p_\alpha$.
Then
\[
 \sum_{t=0}^{k-1}
 \left.\frac{P_{kl+t}}{\Delta^{M-l}}\right|_{c(0)}Y^t
 \equiv
 \left(\frac{-A^2}{D_0(0)}\right)^{M-l}
 \sigma_{M-l}\big((p_\alpha)_\alpha\big) H_0(Y) \pmod{Y^k}.
\]
Coefficients beyond the degree of $\Pi$ are taken as zero.
\end{corollary}
\begin{proof}
The product for a fixed $\alpha$ in \eqref{localfactor} vanishes
on substituting $s=h_\alpha(Y)^k/A^2$. In the two-variable
power series ring it therefore equals a unit times
$Y^k-A^2s p_\alpha(Y)$. That unit equals $1$ at $s=0$.
Extract $[s^{M-l}]$ in \eqref{factor} modulo $Y^{k(l+1)}$.
Any positive power of $s$ from a unit or the cofactor forces at
least $l+1$ factors $Y^k$. Divide by $Y^{kl}$ and use
$\Delta(c(s))=sD_0(s)$ and \eqref{coeffdiv}.
\end{proof}
For instance the constant term of the congruence gives
\[
 \left.(P_{kl}/\Delta^{M-l})\right|_{c(0)}
 =\binom Ml\left(\frac{-k^kA^2}{D_0(0)}\right)^{M-l}P_N(c(0)).
\]
Sharpness for these coefficients follows if $P_N(c(0))\ne0$.
We do not assume this extra condition.

\section{Certifying a global equation from one germ}\label{cert}
Retain the weights $\wt(c_j)=j$ and $\wt(Y)=2$. Here the
coefficient ring in the reconstruction is important.

\begin{theorem}[Weighted contact test]\label{cutoff}
Suppose $\wt(\Pi)\le W$, and let $Q\in\mathcal A[Y]$ be nonzero
of weight at most $V$. Then
\[
 \Pi\mid Q\quad\Longleftrightarrow\quad
 [T^a]Q(c(s),e(T))=0\ \mathrm{in}\ K
 \quad(0\le a\le\lfloor WV/n!\rfloor).
\]
\end{theorem}
\begin{proof}
Assume $\Pi\nmid Q$. Then $H=\Res_Y(\Pi,Q)\ne0$ by primitivity.
Put $r=\deg_Y\Pi$ and $b=\deg_Y Q$. Each monomial of the resultant
uses $b$ coefficients of $\Pi$ and $r$ of $Q$, with sum of coefficient
indices $rb$, as follows also by rescaling $Y$. Hence
\[
 \wt H\le bW+rV-2rb\le WV/2,
\]
where the second inequality uses $(W-2r)(V-2b)\ge0$.
If the test succeeds to order $B=\lfloor WV/n!\rfloor$, every
permutation and phase in \eqref{localfactor} gives order at least
$B+1$ in $T$ for the same $Q$. Multiplicativity in \eqref{factor}
and monicity of $\mathcal B$ give
\[
 v_\Delta(H)=\ord_s H(c(s))\ge kM(B+1)/k=M(B+1).
\]
The cofactor resultant is integral and cannot lower the order.
As $\wt\Delta=n(n-1)$ and $n(n-1)M=n!/2$, this contradicts
the weight bound. The forward implication is immediate.
\end{proof}

Here is an explicit reconstruction. For each weight $v\le W$ use
the monomials
\[
 c_2^{a_2}\cdots c_n^{a_n}Y^b,\qquad
 \sum_{j=2}^n ja_j+2b=v.
\]
Substitute the germ and impose the test with $V=v$ on their linear
combination with unknown \emph{rational} coefficients. Clear
denominators in the $\mu_i$ at each order and equate polynomial
coefficients. The first weight admitting a nonzero kernel is the
weight of $\Pi$ and the kernel there is one-dimensional. This
follows from the theorem and positivity of all weights. Equivalently,
one may use \eqref{coeffdiv} to replace the coefficient of $Y^b$
by the required power of $\Delta$ times a polynomial of the
remaining weight, dropping negative remaining weights. The algorithm
does not require the degree in $Y$ as input.

The test is for global spectral polynomials. An arbitrary relation
with coefficients adjusted after specializing the $\mu_i$ need not
descend to this ring. For comparison, if $W=2L$, the restriction
to $s,Y$ has total degree at most $L$ since each $c_j(s)$ is affine
in $s$. For a candidate of the same bound, a plane intersection
test at $M$ distinct primitive branches with a common irreducible
carrier gives depth $\lfloor L^2/M\rfloor$. Indeed $e'(0)=k$
makes each parameter primitive and a change of parameter preserving
$s$ is a phase, fixed by this derivative. The global test gives
$\lfloor4L^2/n!\rfloor$, reducing the unrounded bound by $\binom n2$.
The number of scalar equations after clearing denominators is a
separate cost.

\begin{remark}[Relation with the global problem]
The companion manuscript \cite{JacobiEvents} studies all full-support
critical points outside the reflection-fixed and constant-diagonal
loci. The local parameters correspond by $T=t^2$ and the colliding
roots by $\delta^2=s$. The product of interior roots there
is $(-1)^mA$, so the choice of sign can exchange the colliding labels.
The connection uses the following hypotheses from Sections 3--5
of that manuscript. Suppose these ordinary points form a single
arithmetic orbit over the labeled spectral field, with precisely
two points per energy, exchanged by reversal. Then $\deg_Y\Pi$
equals the number $R_n$ of ordinary reversal orbits. Indeed, the
selected branch is ordinary. The product of $Y-E$ over the orbits
is irreducible over the labeled field and invariant under relabeling,
so it descends to the centered coefficient field and remains
irreducible there. A free translation adds a purely transcendental
variable. None of the local or reconstruction results requires
these global hypotheses.
\end{remark}

\section{An explicit prior weight bound}\label{weight}
We include a derivation to make the contact test effective without
a classification of the full-support components. Define
\[
 f_1=2,\qquad f_j=(j+1)!-\sum_{i=1}^{j-1}f_i(j-i+1)! .
\]
\begin{proposition}\label{height}
For $n\ge4$ the weight of $\Pi$ is at most
\[
 W_*=\frac{n!}{2^n}\bigl(f_n-2\cdot 2^{\lceil n/2\rceil}\bigr).
\]
The coarser bound $W_0=n!(n+1)!/2^n$ already follows before
subtracting any special components.
\end{proposition}

\subsection{A polynomial critical locus}
Work in trace zero, with weights $1$ on $x$ and $2$ on $b$.
Let $P_{i:j}$ denote the characteristic polynomial of a consecutive
subchain, equal to $1$ for an empty chain. Set
\begin{equation}\label{N}
 \mathcal N(w)=\sum_{i=1}^k b_i(x_{i-1}-x_i)
             P_{0:i-2}(w)P_{i+1:k}(w).
\end{equation}
The selected stationary points satisfy $\mathcal N=0$ as a
polynomial. To check this, on a real Jacobi path $J$ put
$H=(wI-J)^{-1}$ and let $B$ be its strictly upper part minus
its strictly lower part. Then $[B,J]$ is symmetric tridiagonal
by $HJ=JH$ and is tangent to the orthogonal orbit. In fact the
associated isospectral vector field preserves tridiagonality.
The derivative of $E=(\operatorname{tr} J^2-\sum x_i^2)/2$
along it is
\[
 -2\sum_i(x_{i-1}-x_i)u_iH_{i-1,i}
       =-2\mathcal N(w)/\chi(w)
\]
by a cofactor expansion. Vanishing for all admissible $w$ proves
the assertion, which continues algebraically. Conversely these
directions span the tangent space at a real simple full-support
regular point. Expanding the resolvent gives the directions from
$J,\ldots,J^k$. A linear combination with zero commutator has
skew part commuting with a simple real symmetric matrix, hence
that skew part is zero. The corresponding polynomial in $J$ is
diagonal and commutes with an irreducible tridiagonal matrix, so is
scalar. A polynomial of degree at most $k<n$ constant on the
spectrum is constant. This proves independence.

Let $X_n$ be the scheme cut out by the $n-1$ coefficients of
\eqref{N} in the $2n-2$ trace-zero variables. Temporarily give
all variables ordinary degree one. The top ordinary parts of the
equations are obtained by suppressing every $b$ inside the
continuants. Their generating polynomial divided by $\prod(w-x_i)$
is
\[
 \sum_i b_i\left(\frac{1}{w-x_{i-1}}-\frac{1}{w-x_i}\right).
\]
On a fixed equality pattern of the diagonals with $a$ distinct
values, the $x$ have dimension $a-1$ and the linear equations on
$b$ have rank $a-1$. They are the incidence equations of a connected
graph obtained by identifying vertices of the path. The top system
therefore has dimension $n-1$. The dimension of the original system
is at most this since the associated graded ring for the degree
filtration is a quotient of the top system and has the same dimension
as the original ring. The reverse inequality follows from the number
of equations. Thus these $n-1$ equations in a polynomial ring form a
complete intersection.

For a graded ring $R$ of dimension $t$ use the multiplicity
$\epsilon(R)=\lim_{z\to1}(1-z)^t\operatorname{Hilb}_R(z)$.
Returning to the original weights, the equations have degrees
$3,\ldots,n+1$, so
\begin{equation}\label{mass}
 \epsilon(X_n)=\frac{(n+1)!}{2^n}.
\end{equation}
For a single vertex we use a point of multiplicity one.
We use additivity over components with their generic lengths.
Indeed, in a homogeneous prime filtration the terms of smaller
dimension have zero contribution to the displayed limit, and
localizing at a minimal prime counts exactly the terms at that
prime. Degree shifts do not change the limit.
After subtracting the mean diagonal, the selected branch lies in
$X_n$. The ring $\mathcal A[Y]/(\Pi)$ injects into the coordinate
ring of the reduced union of components met generically by this
branch and its reversal. Indeed its kernel on the branch is exactly
$(\Pi)$, and the Zariski closure of the branch has dimension $n-1$ by dominance on the
spectrum. Multiplication by $x_1-x_m$, nonzero on the branch and
odd under reflection, gives a second independent copy, with a
degree shift. Independence follows by reflecting a putative relation
and evaluating it on the branch. The image ring has multiplicity
$\wt(\Pi)/(2n!)$ by its hypersurface Hilbert series. Comparing the
Hilbert series coefficientwise, then multiplying by $(1-z)^{n-1}$
and taking $z\uparrow 1$, the two copies require multiplicity at
least $\wt(\Pi)/n!$. This argument needs no finiteness of the
projection. Using
\eqref{mass} gives $W_0$.

We compute the multiplicity of the components with all edges
generically nonzero in Appendix~\ref{cuts}. The extra work there
is to account for the scheme structure along the cuts. The result is
\[
 u_n=f_n/2^n.
\]
\subsection{Two further components}
In counting $u_n$ we retain two explicit components. We now
subtract them, keeping track of a possible nonreduced structure.
The reflection-fixed linear space satisfies \eqref{N} by pairwise
cancellation. It has dimension $n-1$ and contributes at least
$2^{-\lfloor n/2\rfloor}$, the multiplicity of its reduced linear
space. The space $x=0$ is another component of dimension $n-1$.
At its generic point use the $n-1$ independent trace-zero diagonal
coordinates as local variables over the field of the $b_i$. The
coefficient of $w^{n-2-j}$ in \eqref{N} has order at least one
and has order at least two for odd $j$, by the parity of the number
of diagonal factors in each continuant term. The local intersection
length is at least the product of these lower orders, hence at least
$2^{\lfloor(n-1)/2\rfloor}$. One way to see this local bound is to
perturb the prescribed lowest homogeneous parts generically. They
then form a regular sequence, with quotient length the product of
their degrees. In a truncation above the last degree of that
homogeneous quotient, specialization can only increase the
dimension of the truncated quotient. The original local length
dominates this truncated length.
The reduced edge space has multiplicity $2^{-(n-1)}$, giving
another contribution at least $2^{-\lfloor n/2\rfloor}$.

For $n\ge4$ these components are distinct, and neither contains
the selected branch, as its limiting interior diagonals are distinct.
Subtracting both contributions from $u_n$ and using the two
copies of the image ring proves Proposition~\ref{height}.
\hfill$\square$

\section{The weight in dimension four}\label{ranksec}
We list the local discriminant order $E_n$, the weight bound $W_*$
and the sufficient truncation $B_*$ for candidates of weight at most~$W_*$.
\[
\begin{array}{rrrrrr}
\toprule
 n&M&N&E_n&W_*&B_*=\lfloor W_*^2/n!\rfloor\\
\midrule
4&1&3&2&54&121\\
5&3&12&39&1050&9187\\
6&12&60&852&25830&926651\\
7&60&360&25380&801360&127416240\\
8&360&2520&1044720&31396680&24448202257\\
\bottomrule
\end{array}
\]
For $n=7$, in particular, $\Delta^{60}\mid P_0$ and
$\Delta^{25380}\mid\Disc_Y\Pi$. The comparison of truncations
is $2675741040$ versus $127416240$ at the indicated weight bound.
These figures give no evaluation of the actual energy degree for seven vertices.

\subsection{A rank certificate}
The following smaller linear algebra calculation illustrates the
difference between a rank certificate and an interpolated relation.
Take all monomials
\[
 \Delta^{\mathbf 1_{j<3}}c_2^a c_3^{2b}c_4^cY^j,\qquad
 a+3b+2c+j+6\mathbf 1_{j<3}=27
\]
with nonnegative exponents, ordered first by increasing $j$,
then by $b,c$. These $707$ polynomials are linearly independent,
since at fixed $j$ the common factor is nonzero.
The form of the columns follows from \eqref{coeffdiv}.
Use the $16$ specializations $(\mu_1,\mu_2)=(1,t)$,
$t=2,\ldots,17$, and orders $0$ through $47$ inclusive. For
reproduction put $a_0=(1+t)/4$, $s=T^3/t^2$. The centered
coefficients are
\[
 c_2=t-6a_0^2-s,\quad c_3=2a_0(t-4a_0^2+s),\quad
 c_4=a_0^2(t-3a_0^2)+(3a_0^2-t)s .
\]
Two computations over $\mathbb F_{1000003}$, described in
Appendix~\ref{arithmetic}, give
\[
\begin{array}{c|rrr}
 \textnormal{maximum }j&23&24&27\\ \hline
 \textnormal{columns}&700&703&707\\
 \textnormal{rank}&700&702&706
\end{array}
\]
The only nonpivot column is $c_3^2Y^{24}$. In the row order
specified in Appendix~\ref{arithmetic} the square minor on the
pivot columns and pivot rows has determinant $941522$ modulo
$1000003$. All divisions in the
series calculation are by units at these evaluations. The ranks
are therefore lower bounds for the rational ranks.

\begin{corollary}[Computer-assisted]\label{exact}
On four vertices the primitive equation has weight $54$ and
$Y$-degree $24$. With primitive integer normalization up to sign its
leading coefficient is $2^{24}c_3^2$. Moreover
\[
 v_\Delta(\Disc_Y\Pi)=4,\qquad \ord_s\Disc_Y\mathcal B=2 .
\]
\end{corollary}
\begin{proof}
An odd-weight homogeneous polynomial in these variables would
be divisible by $c_3$, impossible for the primitive relation of
positive $Y$-degree. Thus the weight is even. By Proposition~\ref{height},
it is at most $54$. If it were $54-2l$ with $l\ge1$, the distinct
multiples $c_2^l\Pi$ and $c_2^{l-1}Y\Pi$ would both satisfy
\eqref{coeffdiv} at weight $54$ and give two independent kernel
vectors. This contradicts rank at least $706$.

Consequently the rational sample kernel is a line and contains
the true relation. The modular pivot pattern alone cannot certify
an upper bound on its degree. Instead take the integer vector in
\texttt{vector.json}, in the column order above. Exact substitution
gives zero in all $768$ rows (Appendix~\ref{arithmetic}).
The only surviving term with $j\ge24$ is $2^{24}c_3^2Y^{24}$.
Hence the vector specifies the relation up to a rational scalar.
For integer normalization, the terms of $Y$-degree at least three
are ordinary distinct monomials. For the first three coefficients,
multiplication by the primitive polynomial $\Delta$ preserves
content by Gauss's lemma. Thus the gcd of the vector entries, which
is one, also gives the content in the ordinary monomial basis.

To compute the discriminant set $\mu=(1,t)$ and
$F(s,y)=4^{54}\Pi(c(s),y/16)$. Homogeneity permits this
normalization since a common rescaling sends $s$ and $Y$ to the
same nonzero multiple. Write $F=F_0+sF_1+O(s^2)$.
Both $4$ and $4t^2$ are double roots of $F_0$ generically.
Here are reproducible details. The four evaluations of $F_0,F_0'$
at these two arguments are polynomials in $t$ of degree at most
$54$ by weight. All vanish at $t=2,\ldots,56$ over the integers.
At $t=2$ modulo $1000003$ the values
\[
 [y^3]F_0,\quad [y^{24}]F_0,\quad F_1(4),\quad F_1(16)
\]
are $374763,647427,941874,177954$, respectively. The monic gcd of
$F_0/y^3$ with its derivative is $y^2-20y+64$. The computation
in \texttt{checkdisc.py} uses arithmetic modulo $s^2$.
The degree is preserved, so the gcd degree can only increase at
specialization, by the minors of the Sylvester matrix. Hence these
are exactly the two double roots away from zero and all other
nonzero roots are simple. The multiplicity at zero is exactly three.

The factor at zero is accounted for by $\mathcal B$ and contributes
two by Theorem~\ref{bounds}. Each double root $\rho$ has
$F_1(\rho)F_0''(\rho)\ne0$. Substitution of $y=\rho+\sqrt{s}\,z$
and division by $s$ give two distinct initial roots, contributing
one to the valuation of the discriminant. Cross differences and
the leading coefficient are units. Lemma~\ref{val} gives the sum
$2+1+1=4$.
\end{proof}

Thus the local lower bound need not be an equality for the global
discriminant. It remains to determine which other collisions account
for the excess in higher dimensions. The finite reconstruction uses
only $47$ orders beyond the constant term because existence follows
from the weight bound. Theorem~\ref{cutoff}, in contrast, tests a
given candidate by a symbolic substitution.

\appendix
\section{The multiplicity of the uncut locus}\label{cuts}
We give the multiplicity argument since counting only the underlying
sets could change the bound. For a cut at edge $i$, write $L,R$
for its left and right blocks, $L^-,R^+$ for the blocks with the
incident vertices deleted, and $\chi_L,\mathcal N_L$ and so on
for their polynomials. An empty block has $\mathcal N=0$.
At $b_i=0$,
\[
 \chi=\chi_L\chi_R,\qquad
 \mathcal N=\mathcal N_L\chi_R+\chi_L\mathcal N_R .
\]
On any component of $X_n$ contained in this cut, the two spectra are
generically coprime. Indeed adding $\Res_w(\chi_L,\chi_R)=0$
to the cut equations forces a cross-block equality in the ordinary
top system. The top of the resultant is, up to sign, the product
of all cross-block diagonal differences. This follows by scaling
all variables by $t$ and the spectral variable by $t$ and taking
the leading power of $t$. The two contracted subpaths then share
a vertex, so the incidence rank is still $a-1$ with one fewer edge
variable. The dimension is at most $n-2$. On the coprime locus
the two block polynomials $\mathcal N_L,\mathcal N_R$ vanish
separately by their degree bounds.

To check multiplicity, take an ordered decomposition into maximal
uncut blocks. At a generic point the blocks have pairwise coprime
spectra by the preceding argument for every cut. For each cut use
one equation given by the sum of residues of $\mathcal N/\chi$
around the spectrum of the prefix ending at that cut. This defines
an analytic linear combination of the coefficient equations near
the point, using fixed contours. Equivalently it is the coefficient
at infinity of the corresponding partial fraction part. It vanishes
whenever its own bridge is zero. On that hypersurface the ratio is
the sum of the two block ratios, each $O(w^{-2})$ at infinity.
Thus this equation is a multiple of its own bridge variable.

The multiplier is generically a unit. At a stationary cut, the
derivative of $\mathcal N/\chi$ with respect to $b_i$ is
\[
 \frac{ (x_{i-1}-x_i)\chi_{L^-}\chi_{R^+}
          -\mathcal N_{L^-}\chi_{R^+}
          -\chi_{L^-}\mathcal N_{R^+} }
      {\chi_L\chi_R}.
\]
This follows by expanding the continuants at the bridge.
Translate the entire right group by a scalar $t$, recentering the
whole path if necessary. Such translations preserve the cut block
equations. On a fixed contour about the left spectrum before
recentering, $\chi_{R^+}/\chi_R=-1/t+O(t^{-2})$ and
$\mathcal N_{R^+}/\chi_R=O(t^{-3})$. The derivative tends to
$\chi_{L^-}/\chi_L$, whose finite residues sum to one. Hence the
multiplier is nonzero generically on every such product of block
components. This contour argument allows multiple roots inside
a block. Each of the finitely many nonvanishing conditions holds on
a dense open set of the translation parameters.

Consequently the local ideal contains every bridge variable.
After they are set to zero the remaining equations generate the
block ideals, by partial fractions with coprime denominators.
In detail, the product of the centered block loci and the
space of translations subject to total trace zero has dimension
$\sum(n_i-1)+t-1=n-1$. Each product of geometric components is
irreducible over an algebraic closure. Consequently an irreducible
component with this cut pattern and generically coprime blocks
is a whole such product. At general closed points the analytic
ideal equality just obtained also holds after completion. Hence the
scheme near those points is the product of the block schemes and
the translation space. To compute the length at a minimal prime of this product, take
prime filtrations of the block rings over the algebraically closed
ground field. Tensoring over that field is exact. After localization,
only the factors for the chosen block components survive, each with
length one, since the product of the reduced components is integral.
The number of surviving factors is the product of the generic lengths.
This argument concerns multiplicities at generic points and does not
require the block schemes to be reduced. Conversely every such product with generically uncut
blocks is contained in $X_n$ and has full dimension. The ordered
list of its maximal blocks is unique. Translation parameters have
weight one. If $u_j$ is the multiplicity contributed by the
components on which no edge vanishes identically, additivity
over top-dimensional components gives
\[
 \frac{(n+1)!}{2^n}
  =\sum_{n_1+\cdots+n_t=n}\prod_{i=1}^t u_{n_i},
\]
summed over ordered compositions with positive parts. Splitting
off the first part gives $u_n=f_n/2^n$.

\section{Exact arithmetic and the rank calculation}\label{arithmetic}
For a reproducible arithmetic check, set $\mu_i=i^2+3$ for
$1\le i\le m$ and work modulo $10000019$. The accompanying
program uses the full characteristic polynomial and \eqref{N}.
It enumerates one representative per reversal orbit and compares
all coefficients from $e_2$ to $e_{n+2}$ for $4\le n\le8$.
For each tested index the number of distinct values is the predicted
number of classes. For $n=9$ it obtains $21,420,2520$ at indices
$2,3,4$. For $n=10$ it obtains $28,840,10072,20138$ at indices
$2,3,4,5$, compared with generic class counts $28,840,10080,20160$.
The extra coincidences in this finite field do not involve the class
of the reference ordering. These computations illustrate the
specialization issue. The proofs do not rely on a numerical
noncollision assumption.

For clarity, the recurrence in the program sets
$f_L(0)=T^k q_L$, $f_R(0)=T^k q_R$. It enforces
$\chi(\mu_i)=0$, $\mathcal N(\mu_i)/T=0$, and the constant and
linear equations at zero for the spectrum, together with
$\mathcal N(0)/T^{k+1}=0$. To see regularity of the last quotient, observe that at zero
the left minor before edge $i$ equals
\[
 \frac{b_1\cdots b_{i-1}P_{i:m}(0)}{P(0)}
       +\mathbf 1_{i>1}T^k q_L P_{1:i-2}(0),
\]
by the continuant recurrence, and the right minor is its reflection.
In the product of the two leading terms in \eqref{N}, the remaining
sum after removing $T^k Z/P(0)^2$ is
$\sum_i(x_{i-1}-x_i)P_{i:m}(0)P_{1:i-1}(0)$.
Modulo $T$ it telescopes to $P(0)(x_0-x_k)=0$.
The terms involving an endpoint correction start at order $k+1$.
At the initial point the two last derivative rows in $q_L,q_R$
have linear parts $A(q_L+q_R)$ and $A(q_R-q_L)$, respectively.
Thus each order is recovered by triangular linear solves. The
code independently substitutes the resulting series back into
the undivided equations for all representatives through $n=8$ and
for the reference word and its reversal when $n=9,10$.

\subsection*{Why the reductions certify a lower bound}
Use the interior $x_i$, the $z_i$ and $q_L,q_R$ as unknowns.
The first $m$ spectral equations have diagonal derivatives
$-\chi_*'(\mu_i)|_{T=0}$ in the $x_i$. In the next $m$ equations
the $z$-rows of $\mathcal N(\mu_i)/T$ are the differences
$\chi_*'(\mu_i)|_{T=0}(z_{i+1}-z_i)$, as only the two incident
edges survive at the base point. The row
$(\chi(0)-\chi_*(0))/T^k$ has $z$-differential
$-A^{-1}\sum \dd z_i$ there. None of these rows sees the two $q$'s
at order zero. The remaining equations are
$(\chi'(0)-\chi_*'(0))/T^k$ and $\mathcal N(0)/T^{k+1}$,
with the two linear parts computed above. The determinant is a
unit whenever $2k$, all interior roots and all their pairwise
differences are units. By Proposition~\ref{saddle} and
\eqref{N} the characteristic-zero germ satisfies this system,
including the divisibilities at both endpoints. The triangular
recursion therefore reduces coefficient by coefficient at every
sample used here. In particular any nonzero modular minor
certifies a nonzero rational minor.

\subsection*{Two implementations for four vertices}
The program \texttt{verify.cjs} uses evaluations at the two interior
roots. The independent program \texttt{four.py} works with coefficients
in $w$. Write $x=(a,b,c,d)$, $z=(l,h,r)$ and define
\[
 L=(w-a)(w-b)-Tl,\qquad R=(w-c)(w-d)-Tr,\qquad
 U=(w-a)(w-d).
\]
The two polynomial identities it uses are
\[
 \chi=LR-ThU,\qquad
 \mathcal N/T=l(a-b)R+h(b-c)U+r(c-d)L.
\]
It replaces the four evaluation rows by the coefficients of
$w^3,w^2$ in $\chi-\chi_*$ and of $w^2,w$ in $\mathcal N/T$.
The lower coefficients are already fixed by the other three
rows, so the replacement is invertible by Vandermonde
interpolation at $1,t$. For both $q$'s the initial value is
$(1+t)/t^3$, as direct substitution shows. For the resulting
system $F(T,v)$ the program obtains each column of $F_v(0,v_0)$
by adding $T$ to one variable and taking the change at order one.
At order $a$ it solves
\[
 F_v(0,v_0)v_a=-[T^a]F(T,v_{<a}).
\]
It also computes the centered quartic by translation and checks
the product of squared gaps against
\[
 27\Delta=4(c_2^2+12c_4)^3-
 (72c_2c_4-27c_3^2-2c_2^3)^2 .
\]

The matrix rows start in lexicographic order $(t,a)$ with
$2\le t\le17$ and $0\le a\le47$. Scan columns from left to
right. At each pivot swap the first available row with a nonzero
entry into the next position, eliminate below, and record the
original row index. The determinant in Section~\ref{ranksec} uses
these indices in the order recorded and the pivot columns in
increasing order. Its value is the product of the pivots before
normalization. The two programs compute the same matrix over
$\mathbb F_{1000003}$ and use different elimination orders.

\subsection*{An integer kernel and an independent identity}
The vector was found by solving for the free coordinate modulo
successive primes and rational reconstruction. Verification uses
only integers. In \texttt{exact.py} put $L_0=(6t(t-1))^3$,
$T=L_0 u$. Multiply each $q$ by $L_0^3$ so that the prescribed
endpoint corrections are $u^3$ times the new variables. Solve the
seven rows just described through order $46$, using integer divisions
with zero remainder. Substitute the answer back and check the
residuals through that order, including the three divisions by
$u^3$. The result determines $Y=T(l+h+r)$ through order $47$.
Replace $c_i,\Delta,Y$ by $4^ic_i,4^{12}\Delta,16Y$ respectively
to clear the centering denominators. Each row of order $a$ is
thereby multiplied by $4^{54}L_0^a$. The supplied vector has
zero dot product with each such row.

The additional check \texttt{chart.py} bypasses the series altogether.
For independent $p,k'$ set $d=p(1-p)$ and take diagonal
$d(k'+2,2p-k',-2p-k',k'-2)$ with squared edges
\[
 4d\big(p((1-k')^2-p^2),-(1+p)((1-p)^2-(k')^2),
 p((1+k')^2-p^2)\big).
\]
Form $\chi,\mathcal N$ directly and substitute its centered
coefficients and the edge sum into the recovered polynomial.
Both the numerator $\mathcal N$ and this substitution vanish
identically. Indeed a diagonal entry has bidegree at most $(3,1)$,
an edge square at most $(6,2)$. Thus every expression tested has
bidegree at most $(162,54)$ by weight. The integer checks use the
whole grid $[-81,81]\times[-27,27]$ of lattice points. This test
requires no dominance assertion for the chart.

\raggedright\small
\par\medskip\noindent{\small\textbf{Author contributions and AI use.} Zhonghan Wang directed the research, set the objectives and verification criteria, reviewed the arguments and results, and takes responsibility for the paper. OpenAI ChatGPT and Codex assisted with proof development and verification, literature checks, programming, computational verification and drafting. Google Gemini provided a separate review of selected mathematical arguments.\par}
\bibliographystyle{plain}
\bibliography{references}

\begin{thebibliography}{1}

\bibitem{GKM}
F.~Gesztesy, A.~Kiselev, and K.~A. Makarov.
\newblock Uniqueness results for matrix-valued {Schr{\"o}dinger}, {Jacobi}, and
  {Dirac}-type operators.
\newblock \href{https://arxiv.org/abs/math/0004120v2}{arXiv:math/0004120v2},
  2001.

\bibitem{LSTrec}
Ricardo~S. Leite, Nicolau~C. Saldanha, and Carlos Tomei.
\newblock Reconstruction of tridiagonal matrices from spectral data.
\newblock \href{https://arxiv.org/abs/math/0508099}{arXiv:math/0508099}, 2005.

\bibitem{LSTatlas}
Ricardo~S. Leite, Nicolau~C. Saldanha, and Carlos Tomei.
\newblock An atlas for tridiagonal isospectral manifolds.
\newblock {\em Linear Algebra Appl.}, 429(1):387--402, 2008.
\newblock \href{https://arxiv.org/abs/math/0608558v5}{arXiv:math/0608558v5}.

\bibitem{Tomei}
Carlos Tomei.
\newblock The topology of isospectral manifolds of tridiagonal matrices.
\newblock {\em Duke Math. J.}, 51(4):981--996, 1984.

\bibitem{JacobiEvents}
Zhonghan Wang.
\newblock Algebraic degrees of connectivity changes on isospectral {Jacobi}
  paths.
\newblock Companion manuscript, 2026.

\end{thebibliography}
\end{document}